\documentclass[10pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1in,top=0.8in,bottom=0.9in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{enumitem}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Minkowski content of the CLE4 carpets from two-valued sets},pdfauthor={Yan Ru Pei},pdfkeywords={conformal loop ensemble, CLE4, Minkowski content, Gaussian free field, two-valued sets}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\Disk}{\mathbb D}
\newcommand{\1}{\mathbf 1}
\newcommand{\cF}{\mathcal F}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\CR}{\operatorname{CR}}
\newcommand{\Leb}{\operatorname{Leb}}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=1pt}
\title{\vspace{-2.2em}\bfseries\boldmath Minkowski content of the \(\CLE_4\) carpets\\ from two-valued sets}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25582977}}
\begin{document}
\maketitle
\begin{abstract}
We give a short proof that the carpets of a nested \(\CLE_4\), in a disc or in the plane, have a Minkowski content of dimension \(15/8\). Almost surely, for every loop, the area of the \(r\)-neighbourhood of its carpet inside any dyadic square, divided by \(r^{1/8}\), converges as \(r\to0\) through all real values. The limit is a constant, the same for all carpets, times a measure normalized by its mean. The limit measures are finite, nonzero, without atoms, local and conformally covariant. The convergence itself is part of a theorem of Miller and Yuan for \(\CLE_\kappa\) with \(8/3<\kappa<8\). The proof here is specific to \(\kappa=4\), relies on the coupling with the Gaussian free field, and gives a power rate in \(L^2\) in a fixed domain. The carpet is explored by iterating the two-valued set with values \(\pm\lambda\). A two-point quantity built from the cosine of the field loses at least a factor two at each double step, and this controls all second moments. The same proof applies with the conformal radius in place of the distance. This shows that the conformal Minkowski content of the two-valued set with values \(\pm2\lambda\) exists, a question left open by Schoug, Sep\'ulveda and Viklund.
\end{abstract}

\section{Introduction}

\subsection{Results}

A nested \(\CLE_4\) in a simply connected domain \(D\ne\C\) is a random countable family of disjoint simple loops. The outermost loops form a \(\CLE_4\) in \(D\), and inside each loop one places, independently, a nested \(\CLE_4\) of the domain it bounds \cite{Sh,SW}. In the plane it is the limit of the ensembles in large discs \cite{KW}. For a loop \(L\) let \(\Int L\) be the domain it bounds. The \emph{carpet} \(K_L\) is the closure of \(\Int L\) minus the interiors of the outermost loops inside \(L\). In a disc there is also the \emph{outermost carpet}, the closed disc minus the interiors of the outermost loops. We write \(d(x,K)\) for the Euclidean distance and \(\CR(x,O)\) for the conformal radius, seen from \(x\), of the component of an open set \(O\) that contains \(x\).

\begin{theorem}\label{th:main}
There is a constant \(C_*\in[4/\pi,\,4^{9/8}/\pi]\) such that the following holds for the nested \(\CLE_4\) in a disc and in the plane. For every carpet \(K\) there is a random measure \(\mu_K\) such that almost surely, for all carpets \(K\) and all bounded dyadic squares \(B\),
\begin{equation}\label{eq:main}
 r^{-1/8}\Leb\{x\in B:d(x,K)<r\}\longrightarrow C_*\,\mu_K(B)\qquad\text{as }r\to0\text{ through all reals.}
\end{equation}
The measures are normalized by their means. Given \(L\), the mean of \(\mu_{K_L}\) is \(\CR(z,\Int L)^{-1/8}dz\) on \(\Int L\). For the outermost carpet of a disc \(D\) it is \(\CR(z,D)^{-1/8}dz\). Moreover, almost surely for all carpets \(K\):
\begin{enumerate}[label=(\roman*)]
\item \(\mu_K\) is finite, not zero and carried by \(K\). It gives no mass to any loop, nor to any Borel set of Hausdorff dimension less than \(7/4\). In particular it has no atoms and does not charge lines.
\item \(\mu_K(B)\) is determined by the intersection of \(K\) with any neighbourhood of \(B\).
\item For every injective holomorphic map \(\varphi:U\to\C\) on an open set \(U\) and every dyadic square \(B\) with closure in \(\varphi(U)\),
\[
 r^{-1/8}\Leb\{y\in B:d(y,\varphi(K\cap U))<r\}\longrightarrow C_*\int_{\varphi^{-1}(B)}|\varphi'|^{15/8}\,d\mu_K .
\]
\end{enumerate}
\end{theorem}

Part (iii) says that the measures are conformally covariant with exponent \(15/8\). It covers conformal maps from the disc onto another domain, and M\"obius maps of the plane, with \(U\) the complement of the pole (near \(\varphi(\infty)\) there is no part of \(\varphi(K)\), since \(K\) is bounded).

The bound \(7/4\) in (i) is what our second moments give, and it is not optimal. By a result of Miller and Yuan, \(\mu_K\) gives no mass to any Borel set of Hausdorff dimension less than \(15/8\). Indeed, they show for the measure of \cite{MS} on the carpets in a disc that almost surely, for every carpet, every compact subset of the disc and every \(a>0\), all balls of small enough radius \(r\) centred at points of the carpet in the compact set have mass at most \(r^{15/8-a}\) \cite[Proposition~1.4]{MY}. By \cite[Theorem~1.2]{MS}, \(\mu_K\) is a constant multiple of that measure (Section~\ref{sec:remarks}). The plane follows as in Section~\ref{sec:all}. The paper \cite{MY} is a preprint, and nothing below uses this stronger form.

In a fixed domain the convergence has a rate. Let \(\Upsilon\) be the carpet of a \(\CLE_4\) in \(D\), without \(\partial D\), and let \(\mu=\mu_D\) be the measure constructed in Section~\ref{sec:measure}. Its mean is \(\CR(z,D)^{-1/8}dz\).

\begin{theorem}\label{th:rate}
Let \(D\) be bounded and simply connected with \(\int_D\CR(z,D)^{-1/4}dz<\infty\), for example a disc. There is a constant \(C\) depending only on \(D\) such that for all Borel sets \(B\subset D\) and all \(0<r\le1\)
\begin{equation}\label{eq:rate}
 \E\Bigl|\,r^{-1/8}\Leb\{z\in B:d(z,\Upsilon)<r\}-C_*\,\mu(B)\Bigr|^2\le C\,r^{1/100}.
\end{equation}
The same holds, with \(4/\pi\) in place of \(C_*\), for \(r^{-1/8}\Leb\{z\in B:\CR(z,D\setminus\Upsilon)\le r\}\). For each \(B\) both quantities also converge almost surely as \(r\to0\).
\end{theorem}

We did not try to optimize the exponent \(1/100\). Nothing is claimed about a radius from which \eqref{eq:main} is accurate for infinitely many carpets at once.

\subsection{Earlier work}

The dimension \(15/8\) is a case of the results in \cite{SSW,MSW}. Miller and Schoug \cite{MS} constructed a conformally covariant measure on the carpets and gaskets of \(\CLE_\kappa\), \(8/3<\kappa<8\), from Liouville quantum gravity, and showed that it is unique up to a constant. At \(\kappa=4\) they obtain it as a limit \(\kappa\uparrow4\). For \(\kappa\ne4\) Cai and Li \cite{CL} gave another proof of existence and uniqueness, with slightly different axioms. They also construct measures on the cut points and boundary touching points of SLE and on the pivotal points of CLE, and ask whether the Minkowski contents of all these sets exist \cite[Section~1.3]{CL}. Miller and Yuan \cite[Theorem~1.2]{MY} prove that the measure of \cite{MS} is the limit of several approximations, among them the Euclidean Minkowski content, almost surely for every gasket of a nested \(\CLE_\kappa\) in a simply connected domain and for all \(8/3<\kappa<8\). So \eqref{eq:main} in a domain is contained in their theorem, for squares at positive distance from the complement of the domain. Their theorem answers the question of Cai and Li for the carpets and gaskets. The value \(\kappa=4\) of Theorem~\ref{th:main} is left out in \cite{CL}, and neither theorem treats the other sets. The argument of Miller and Yuan is a law of large numbers over scales and needs a comparison of the ensembles in two domains. For \(\kappa\le4\) this comparison uses the Brownian loop soup and a resampling argument. We do not use these results. What we add is a short proof at \(\kappa=4\) from published work on the Gaussian free field, and the rate \eqref{eq:rate}. For box counts of \(\CLE_4\) carpets, convergence in \(L^2\) was proved by Alcalde L\'opez, Heeney and Lis \cite[Theorem~1.6]{AHL} through a discrete model.

Aru and Lupu \cite{AL} compute the limits of the renormalized one-point and two-point probabilities for \(\CLE_4\) carpets, the latter in terms of theta functions. Together with a uniform bound for two radii, such as Proposition~\ref{pr:two} below, their two-point limit also gives convergence in \(L^2\) in a fixed domain, without a rate. They note that their techniques also apply to the conformal radius \cite[footnote~2]{AL}. With the same bound this would give the existence of the conformal content below in \(L^2\).

For the two-valued sets \(A_{-a,b}\) of the Gaussian free field, Schoug, Sep\'ulveda and Viklund \cite{SSV} construct a measure of the right dimension from the imaginary chaos. They show that it agrees up to a constant with the conformal Minkowski content, in which \(d(z,\cdot)\) is replaced by the conformal radius, if that content exists. On its existence they write that they ``do not currently have a proof'' \cite[Section~6]{SSV}. Later papers \cite[Section~1]{MaS}, \cite[Section~1.1, remark~(iv)]{AS} still state the identification under the condition that the content exists. The introduction of \cite{AS} also describes the measures of \cite{AHL} as conformal Minkowski contents, without a proof. Since \(\Upsilon\) is the set \(A_{-2\lambda,2\lambda}\), the second part of Theorem~\ref{th:rate} settles the case \(a=b=2\lambda\). We are not aware of an earlier proof. The method of \cite{MY} may also apply to it, see their Remark~1.1. The constant \(4/\pi\) is the one they compute under the assumption of existence. The idea to study a two-valued set through the conditional expectation of the cosine of the field is also theirs. Their two-point estimate explores the set at once and uses frequencies below the critical one. We work at the critical frequency and stop the exploration half way.

\subsection{The idea}\label{sec:idea}

Normalize the zero-boundary Gaussian free field \(\Gamma\) in \(D\) so that its covariance is \(G_D(z,w)=-\log|z-w|+O(1)\). Then \(2\lambda=\pi\). The \(\CLE_4\) carpet is the two-valued set \(A_{-2\lambda,2\lambda}\), whose complement consists of the interiors of the loops, with boundary values \(\pm2\lambda\). It can be reached in steps. First explore \(A_{-\lambda,\lambda}\). In each complementary component the field is a constant \(\pm\lambda\) plus a new zero-boundary field, so one can explore \(A_{-\lambda,\lambda}\) again. After this \emph{double step} the values are \(-2\lambda\), \(0\) or \(2\lambda\) (Figure~\ref{fig:step}). A component with value \(\pm2\lambda\) is the interior of a loop. We call it killed. In a component with value \(0\) the exploration starts afresh.

\begin{figure}[t]
\centering
\begin{tikzpicture}[line width=0.6pt,every node/.style={font=\small}]
\foreach \y/\t in {-1.5/{-2\lambda},-.75/{-\lambda},0/0,.75/{\lambda},1.5/{2\lambda}} {\draw[black!18] (0,\y)--(9.2,\y); \node[left] at (-.1,\y) {\(\t\)};}
\foreach \x in {0,4} {
 \draw[ink] (\x,0)--(\x+2,.75) (\x,0)--(\x+2,-.75);
 \draw[ink] (\x+2,.75)--(\x+4,0) (\x+2,-.75)--(\x+4,0);
 \draw[dualc] (\x+2,.75)--(\x+4,1.5) (\x+2,-.75)--(\x+4,-1.5);
 \fill[ink] (\x,0) circle (1.6pt) (\x+2,.75) circle (1.6pt) (\x+2,-.75) circle (1.6pt);
 \fill[dualc] (\x+3.93,1.43) rectangle (\x+4.07,1.57) (\x+3.93,-1.57) rectangle (\x+4.07,-1.43);
}
\fill[ink] (8,0) circle (1.6pt);
\draw[ink,dashed] (8,0)--(9.1,.41) (8,0)--(9.1,-.41);
\node[dualc,right] at (4.1,1.68) {killed}; \node[dualc,right] at (8.1,1.68) {killed};
\node[ink,above] at (4,.12) {alive}; \node[ink,above] at (8,.12) {alive};
\end{tikzpicture}
\caption{The value of the component that contains a fixed point, over two double steps. Each segment is one exploration of \(A_{-\lambda,\lambda}\). Two points that stay in the same component follow the same path, so given this they survive a double step with probability \(1/2\).}\label{fig:step}
\end{figure}

For a fixed point \(z\), the conformal radius of its component changes in one step by a factor \(e^{-\tau}\), where \(\tau\) is the exit time of Brownian motion from \((-\pi/2,\pi/2)\), and \(\E e^{\tau/8}=\sqrt2\). The value in the second step is a fair coin, so \(z\) survives a double step with probability \(1/2\), whatever the geometry. Hence \(\1\{z\text{ alive}\}\CR(z)^{-1/8}\) is a martingale, as \(\frac12\cdot\sqrt2\cdot\sqrt2=1\). These martingales, integrated over \(z\), converge to \(\mu\).

The main point is a bound for two points \(z,w\). As long as they stay together they share all coins, so they survive \(n\) double steps together with probability at most \(2^{-n}\). But the conformal radii also shrink, and the plain Cauchy--Schwarz bound for \(\E[(\CR(z)\CR(w))^{-1/8};\text{together}]\) grows by a factor \(2.54\) per double step. The remedy is to include the Green function. Up to renormalization, the expectation of \(\cos\frac12(\Gamma(z)-\Gamma(w))\) is
\[
 K_D(z,w)=\bigl(\CR(z,D)\CR(w,D)\bigr)^{-1/8}e^{G_D(z,w)/4}.
\]
Condition on one exploration of \(A_{-\lambda,\lambda}\), with values \(h\). If \(z,w\) are still together, we get the same quantity in the new component. If not, we get a term with the factor \(\cos\frac12(h(z)-h(w))\). The values differ by \(0\) or \(\pm2\lambda=\pm\pi\), so this factor is \(1\) or \(0\), and never negative. So the expectation of \(K\) in the common component does not increase in a step, and the shared coin gives a factor \(1/2\) in each double step. This bounds all second moments. The first moment needs a one-point estimate with a rate, which follows from the renewal structure of the exploration.

The argument is special to \(\kappa=4\). Only there is the carpet a set on whose complement the free field has constant boundary values, so that the exploration, the coins and the cosine all come from one field.

\section{The exploration}\label{sec:explore}

Throughout \(D\ne\C\) is simply connected and \(\Gamma\) is the zero-boundary field in \(D\) normalized as above. Koebe's theorem gives \(d(z,\partial O)\le\CR(z,O)\le4d(z,\partial O)\) for \(O\) simply connected. By a component we mean a component of the complement in \(D\) of the set explored so far. We write \(O(z)\) for the component of \(z\), and constants \(C\) are universal unless stated otherwise. We use the following published results. Bounded-type thin local sets are defined in \cite[Definition~7]{ASW}. On the complement of such a set \(A\) the field is a bounded harmonic function \(h\) plus, given \((A,h)\), a zero-boundary field that is independent in the different components.

\begin{proposition}\label{pr:in}
\begin{enumerate}[label=(\alph*)]
\item \textup{\cite[Proposition~2]{ASW}} For \(a,b>0\) with \(a+b\ge2\lambda\) there is exactly one bounded-type thin local set \(A_{-a,b}=A_{-a,b}(\Gamma)\) with \(h\in\{-a,b\}\). It is a function of \(\Gamma\).
\item \textup{\cite[Proposition~4]{ASW}} \(A\cup\partial D\) is connected for every bounded-type thin local set \(A\).
\item \textup{\cite[Proposition~20 and its proof]{ASW}} For fixed \(z\), \(\log\CR(z,D)-\log\CR(z,D\setminus A_{-a,b})\) has the law of the exit time from \((-a,b)\) of a Brownian motion started at \(0\).
\item \textup{\cite[Theorem~2.20]{ALS}} \(A_{-2\lambda,2\lambda}\) has the law of the \(\CLE_4\) carpet. Its loops are simple, disjoint, locally finite and do not touch \(\partial D\).
\item \textup{\cite[Section~5]{SSV}} \(D\setminus A_{-\lambda,\lambda}\) has infinitely many components.
\end{enumerate}
\end{proposition}

By (b) all components below are simply connected. We take \(\Upsilon=A_{-2\lambda,2\lambda}(\Gamma)\).

\paragraph{Double steps.} Explore \(A_{-\lambda,\lambda}(\Gamma)\), with values \(h=\pm\lambda\). In each component \(O\) the field \(\Gamma^O=\Gamma-h\) is a zero-boundary field. Explore \(A_{-\lambda,\lambda}(\Gamma^O)\). The total values are now \(-2\lambda,0,2\lambda\). Components with value \(\pm2\lambda\) are \emph{killed} and not explored further. Components with value \(0\) are \emph{alive}, and in them the double step is repeated. Let \(A_n\) be the set explored after \(n\) double steps, \(O_n(z)\) the component of \(z\) and \(\cF_n\) the information obtained. A fixed point is almost surely not in \(A_n\), so \(\Leb(A_n)=0\).

\begin{lemma}\label{le:steps}
\begin{enumerate}[label=(\alph*)]
\item In one single step \(\tau=\log\CR(z,D)-\log\CR(z,O(z))\) satisfies \(\E e^{a\tau}=c_a:=1/\cos(\pi\sqrt{a/2})\) for \(0<a<1/2\). In particular \(c_{1/8}=\sqrt2\), \(c_{1/4}^2=5.07\ldots\) and \(c_{3/8}=4.78\ldots\)
\item Given \(\cF_n\) and all sets explored in the double step \(n+1\), an alive component of step \(n\) and a point \(z\) in it, \(z\) is alive after step \(n+1\) with conditional probability \(1/2\). If \(z,w\) are in the same component after step \(n+1\), they are both alive or both killed.
\item If \(O\) is alive after \(n\) double steps, then \(\Upsilon\cap O\) is the set \(A_{-2\lambda,2\lambda}(\Gamma^O)\). So, given \(\cF_n\), the alive components contain independent \(\CLE_4\) carpets. The killed components are interiors of loops of \(\Upsilon\). Almost surely the interior of every loop of \(\Upsilon\) is a killed component after finitely many double steps.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This is Proposition~\ref{pr:in}(c) with the interval \((-\pi/2,\pi/2)\).

(b) By uniqueness \(A_{-\lambda,\lambda}(-\Gamma)=A_{-\lambda,\lambda}(\Gamma)\), and \(h\) changes sign with \(\Gamma\). So given the set \(A_{-\lambda,\lambda}\), the value in the component of \(z\) is a fair coin. We apply this to the second single step. The component of \(z\) is alive if the second value is opposite to the first. The value is constant on components, which gives the last claim.

(c) Let \(A'\) be the union of \(A_n\) and the sets \(A_{-2\lambda,2\lambda}(\Gamma^O)\) over all alive components \(O\). It is relatively closed in \(D\), because points in infinitely many different components can accumulate only at \(A_n\). It is a local set on whose complement \(h=\pm2\lambda\). By Proposition~\ref{pr:in}(b), used in \(D\) and in the components, \(A'\cup\partial D\) is connected, so there is no component of \(A'\) away from \(\partial D\). For fixed \(z\), \(\log\CR(z,D)-\log\CR(z,D\setminus A')\) is bounded by a sum of \(2n\) independent copies of \(\tau\) and an independent exit time from \((-\pi,\pi)\). It has a finite exponential moment of some order \(a>0\), so by Koebe the expected area of the \(\varepsilon\)-neighbourhood of \(A'\), in a compact set, is \(O(\varepsilon^a)\). By the criterion after \cite[Definition~7]{ASW} the set \(A'\) is a bounded-type thin local set, and by uniqueness \(A'=\Upsilon\). This proves the first two claims. For the last one, a point \(z\) with rational coordinates is alive after \(n\) double steps with probability \(2^{-n}\), so almost surely all rational points off \(\Upsilon\) are killed at some time. The interior of each loop contains such a point.
\end{proof}

By Lemma~\ref{le:steps}(a), (b), and conformal invariance,
\begin{equation}\label{eq:mart}
 M_n(z)=\1\{z\text{ alive after }n\}\,\CR(z,O_n(z))^{-1/8}
\end{equation}
is a martingale, and, killed components included,
\begin{equation}\label{eq:mom}
 \E\,\CR(z,O_n(z))^{-a}\le c_a^{2n}\,\CR(z,D)^{-a}\qquad(0<a<1/2).
\end{equation}
A segment from \(z\) to \(\Upsilon\) leaves the interior of the loop around \(z\) through this loop. So for fixed \(z\), almost surely, \(d(z,\Upsilon)\) is the distance from \(z\) to the \(\CLE_4\) loop around \(z\) in \(O_n(z)\) if \(z\) is alive after \(n\), and \(d(z,\Upsilon)=d(z,\partial O_n(z))\) if \(z\) is killed. In the second case it is \(\cF_n\)-measurable.

\section{One point}\label{sec:one}

Aru and Lupu \cite[Proposition~4.2]{AL} state the limit in the next proposition without a rate, with a formula for the constant. We need a rate and give a proof.

\begin{proposition}\label{pr:one}
Let \(\ell\) be the \(\CLE_4\) loop around \(0\) in \(\Disk\). There is \(C_*\in[4/\pi,4^{9/8}/\pi]\) with
\begin{equation}\label{eq:one}
 \bigl|u^{-1/8}\,\Prob[d(0,\ell)<u]-C_*\bigr|\le C\,u^{1/16}\qquad(0<u\le1).
\end{equation}
For all \(D\), \(z\in D\) and \(r>0\), with \(R=\CR(z,D)\) and \(C_0=4^{9/8}/\pi\),
\begin{equation}\label{eq:oneD}
 \Prob[d(z,\Upsilon)<r]\le C_0\,(r/R)^{1/8},\qquad
 \bigl|r^{-1/8}\Prob[d(z,\Upsilon)<r]-C_*R^{-1/8}\bigr|\le C R^{-1/8}(r/R)^{1/16}.
\end{equation}
\end{proposition}
\begin{proof}
\emph{The upper bound.} Let \(T_\pi\) be the exit time of Brownian motion from \((-\pi,\pi)\), started at \(0\). The alternating series
\begin{equation}\label{eq:series}
 \Prob[T_\pi>t]=\frac4\pi\sum_{k\ge0}\frac{(-1)^k}{2k+1}\,e^{-(2k+1)^2t/8}\qquad(t>0)
\end{equation}
gives \(\Prob[T_\pi>t]\le\frac4\pi e^{-t/8}\). By Proposition~\ref{pr:in}(c), \(\log R-\log\CR(z,D\setminus\Upsilon)\) has the law of \(T_\pi\). If \(d(z,\Upsilon)<r\) then \(\CR(z,D\setminus\Upsilon)<4r\), and the first bound in \eqref{eq:oneD} follows. If \(\CR(z,D\setminus\Upsilon)<r\) then \(d(z,\Upsilon)<r\), so \(C_*\ge4/\pi\) once the limit exists.

\emph{The limit.} Let \(\mathsf G(u)=\Prob[d(0,\ell)<u]\), so \(\mathsf G=1\) on \([1,\infty)\), and \(q(x)=e^{x/8}\mathsf G(e^{-x})\). Let \(S_n=-\log\CR(0,O_n(0))\). As long as \(0\) is alive, \(S\) has independent steps distributed as \(\tau_1+\tau_2\), two independent copies of \(\tau\), and an independent fair coin decides about survival after each step. The density of \(\tau\) is bounded by \(Ce^{-t/2}\), so the density \(f\) of \(\tau_1+\tau_2\) satisfies \(f(t)\le Ce^{-3t/8}\).

\emph{Step 1: the renewal density.} The measure \(\sum_{n\ge1}\Prob[0\text{ alive after }n,\ S_n\in dt]\) has the exponential moments \(\sum_{n\ge1}F^n=F/(1-F)\) with \(F=c_a^2/2\), for \(0<a<1/8\). Since \(2\cos^2\phi-1=\cos2\phi\), this equals \(1/\cos(\pi\sqrt{2a})=\E e^{aT_\pi}\). So the measure has the density \(g\) of \(T_\pi\). By \eqref{eq:series} it is bounded and \(|e^{t/8}g(t)-\frac1{2\pi}|\le Ce^{-t}\) for \(t\ge0\).

We fix \(5\le l\le x\) and explore until \(0\) is killed or \(S_n>x-l\), whichever comes first. Let \(\nu\) be this step. Before it, \(0\) is alive and \(S_{\nu-1}\le x-l\). By Step 1, the sum over \(n\ge1\) of the laws of \(S_{n-1}\) on the event that \(0\) is alive after \(n-1\) steps is a unit mass at \(0\) (from \(n=1\)) plus \(g(s)ds\). The next increment has density \(f\) and is independent of the past, and so is the coin.

\emph{Step 2: \(0\) is killed at step \(\nu\).} Then \(\ell=\partial O_\nu(0)\) and \(d(0,\ell)\ge\frac14e^{-S_\nu}\) by Koebe. So \(d(0,\ell)<e^{-x}\) implies \(S_\nu>x-\log4\), that is, an increment larger than \(x-\log4-s\) from \(S_{\nu-1}=s\le x-l\). This has probability at most \(Ce^{-3(x-s)/8}\). With \(g(s)\le Ce^{-s/8}\),
\begin{equation}\label{eq:killed}
\begin{split}
 \Prob[0\text{ killed at }\nu,\ d(0,\ell)<e^{-x}]&\le Ce^{-3x/8}+C\int_0^{x-l}g(s)\,e^{-3(x-s)/8}ds\\
 &\le Ce^{-3x/8}\bigl(1+e^{(x-l)/4}\bigr)\le Ce^{-x/8}e^{-l/4}.
\end{split}
\end{equation}

\emph{Step 3: the overshoot when \(0\) is alive after \(\nu\).} Write \(X=x-l\) and \(S_\nu=X+\rho\) with \(\rho>0\). Then \(e^{X/8}\,\Prob[0\text{ alive after }\nu,\ \rho\in d\rho]=v_x(\rho)d\rho\), where by the description of \(S_{\nu-1}\), with \(s=X-y\),
\[
 v_x(\rho)=\tfrac12e^{X/8}f(X+\rho)+\tfrac12\int_0^{X}\bigl[e^{(X-y)/8}g(X-y)\bigr]\,e^{y/8}f(y+\rho)\,dy .
\]
For large \(X\) the bracket is close to \(\frac1{2\pi}\). We compare \(v_x\) with
\[
 v(\rho)=\frac1{4\pi}\int_0^\infty e^{y/8}f(y+\rho)\,dy\le Ce^{-3\rho/8}.
\]
There are three errors. By \(f(t)\le Ce^{-3t/8}\) and Step 1 they are at most a constant times
\begin{align*}
 e^{X/8}e^{-3(X+\rho)/8}&=e^{-X/4}e^{-3\rho/8}&&\text{(the first term of \(v_x\)),}\\[-1pt]
 \int_0^Xe^{-(X-y)}e^{y/8}e^{-3(y+\rho)/8}dy&\le \tfrac43e^{-X/4}e^{-3\rho/8}&&\text{(the bracket replaced by \(\tfrac1{2\pi}\)),}\\[-1pt]
 \int_X^\infty e^{y/8}e^{-3(y+\rho)/8}dy&=4e^{-X/4}e^{-3\rho/8}&&\text{(the integral extended to \(\infty\)).}
\end{align*}
So \(|v_x(\rho)-v(\rho)|\le Ce^{-(x-l)/4}e^{-3\rho/8}\).

\emph{Step 4: the conditional probability.} Suppose that \(0\) is alive after \(\nu\) with overshoot \(\rho\), and let \(p\) be the conditional probability of \(d(0,\ell)<e^{-x}\) given \(\cF_\nu\). By Lemma~\ref{le:steps}(c), \(\ell=\psi(\ell')\) with \(\psi:\Disk\to O_\nu(0)\) conformal, \(\psi(0)=0\), \(|\psi'(0)|=e^{-S_\nu}\), and \(\ell'\) an independent copy of \(\ell\). Let \(\delta'=d(0,\ell')\) and \(u=e^{-x}/|\psi'(0)|=e^{\rho-l}\). Koebe's growth theorem says
\[
 \frac{|\zeta|}{(1+|\zeta|)^2}\le\frac{|\psi(\zeta)|}{|\psi'(0)|}\le\frac{|\zeta|}{(1-|\zeta|)^2}\qquad(\zeta\in\Disk).
\]
So \(\delta'/(1-\delta')^2<u\) implies \(d(0,\ell)<e^{-x}\), and this implies \(\delta'/(1+\delta')^2<u\). Let \(u\le1/10\). If \(\delta'<u(1-3u)\), then \((1-\delta')^2\ge1-2u>1-3u\), and the first condition holds. If \(\delta'\ge t:=u(1+3u)\), then the last condition fails, because \(\delta'/(1+\delta')^2\) increases in \(\delta'\) and
\[
 (1+t)^2=1+2u+6u^2+u^2(1+3u)^2\le1+3u,\qquad\text{as } 7u+6u^2+9u^3<1\text{ for }u\le\tfrac1{10}.
\]
Hence
\begin{equation}\label{eq:sand}
 \mathsf G(u(1-3u))\le p\le\mathsf G(u(1+3u))\qquad\text{if }u=e^{\rho-l}\le1/10 .
\end{equation}
For all \(\rho\) the first bound in \eqref{eq:oneD}, in \(O_\nu(0)\), gives \(p\le C_0e^{(\rho-l)/8}\). Also \(\mathsf G(u)\le C_0u^{1/8}\).

\emph{Step 5: the main term.} We claim that
\begin{equation}\label{eq:q}
 q(x)=e^{l/8}\int_0^\infty v(\rho)\,\mathsf G(e^{\rho-l})\,d\rho+O\bigl(e^{-l/8}+e^{-(x-l)/4}\bigr).
\end{equation}
Let \(p(\rho)\) be the mean of \(p\) given that \(0\) is alive after \(\nu\) and given \(\rho\). By \eqref{eq:killed} and Step 3, and since \(e^{x/8}=e^{l/8}e^{(x-l)/8}\),
\[
 q(x)=O(e^{-l/4})+e^{l/8}\int_0^\infty v_x(\rho)\,p(\rho)\,d\rho .
\]
We pass from this integral to the one in \eqref{eq:q} in three moves.
\begin{itemize}
\item \emph{Replace \(v_x\) by \(v\).} The cost is at most \(Ce^{l/8}\int_0^\infty e^{-(x-l)/4}e^{-3\rho/8}e^{(\rho-l)/8}d\rho=4Ce^{-(x-l)/4}\).
\item \emph{Remove \(\rho>l/2\)}, here and in \eqref{eq:q}. Each part is at most \(Ce^{l/8}\int_{l/2}^\infty e^{-3\rho/8}e^{(\rho-l)/8}d\rho=4Ce^{-l/8}\).
\item \emph{Replace \(p(\rho)\) by \(\mathsf G(e^{\rho-l})\) for \(\rho<l/2\).} Here \(u=e^{\rho-l}\le e^{-l/2}\le e^{-5/2}<1/10\), so \eqref{eq:sand} applies. With \(\eta=4e^{-l/2}\), both \(u(1\pm3u)\) lie between \(ue^{-\eta}\) and \(ue^\eta\), because \(-\log(1-3u)\le4u\) for \(u\le e^{-5/2}\). As \(\mathsf G\) is monotone, \(\int_0^{l/2}v(\rho)p(\rho)d\rho\) lies between \(\int_0^{l/2}v(\rho)\mathsf G(e^{\rho\mp\eta-l})d\rho\). We move the shift onto \(v\):
\[
 \int_0^{l/2}v(\rho)\,\mathsf G(e^{\rho\pm\eta-l})\,d\rho=\int_{\pm\eta}^{l/2\pm\eta}v(\rho\mp\eta)\,\mathsf G(e^{\rho-l})\,d\rho .
\]
This differs from \(\int_0^{l/2}v(\rho)\mathsf G(e^{\rho-l})d\rho\) by the change of \(v\), at most \(\eta\int_0^\infty|v'|\) in \(L^1\), and by two end intervals of length \(\eta\). On all these intervals \(e^{\rho-l}\le e^{\eta-l/2}\le2e^{-l/2}\). From \(v(\rho)=\frac1{4\pi}e^{-\rho/8}\int_\rho^\infty e^{t/8}f(t)dt\) we get \(|v'|\le v/8+f/(4\pi)\le Ce^{-3\rho/8}\). So the difference is at most
\[
 \eta\Bigl(\int_0^\infty|v'|+2\sup v\Bigr)\,\mathsf G(2e^{-l/2})\le Ce^{-l/2}e^{-l/16}.
\]
After multiplication by \(e^{l/8}\) this is \(Ce^{-7l/16}\le Ce^{-l/4}\).
\end{itemize}
The sum of these errors is \(O(e^{-l/8}+e^{-(x-l)/4})\), which proves \eqref{eq:q}.

\emph{Step 6: the limit.} The main term in \eqref{eq:q} depends only on \(l\). Let \(x'\ge x\ge7.5\) and use \eqref{eq:q} for \(x\) and for \(x'\) with the same \(l=2x/3\ge5\). This gives \(|q(x')-q(x)|\le Ce^{-x/12}\). So \(q\) converges through all reals, with an error \(O(u^{1/12})\) for \(u=e^{-x}\), which implies \eqref{eq:one}.

\emph{General domains.} Let \(u=r/R\). For \(u\le1/10\) the growth theorem gives, as in \eqref{eq:sand}, that \(\Prob[d(z,\Upsilon)<r]\) lies between \(\mathsf G(u(1-3u))\) and \(\mathsf G(u(1+3u))\), and the second bound in \eqref{eq:oneD} follows from \eqref{eq:one}. For \(u>1/10\) both terms on its left side are at most \(CR^{-1/8}\).
\end{proof}

\section{Two points}\label{sec:two}

For \(z\ne w\) in \(D\) let \(K_D(z,w)=(\CR(z,D)\CR(w,D))^{-1/8}e^{G_D(z,w)/4}\), and let \(\sigma_n\) be the event that \(z\) and \(w\) lie in the same component after \(n\) double steps and that it is alive.

\begin{proposition}\label{pr:K}
For all \(z\ne w\) and \(n\ge0\), \(\ \E\bigl[K_{O_n(z)}(z,w);\,\sigma_n\bigr]\le2^{-n}K_D(z,w)\).
\end{proposition}
\begin{proof}
Consider one single step, \(A=A_{-\lambda,\lambda}\) with values \(h=\pm\pi/2\). We show that
\begin{equation}\label{eq:K}
\begin{split}
 K_D(z,w)={}&\E\bigl[K_{O(z)}(z,w);\,O(z)=O(w)\bigr]\\
 &+\E\Bigl[\bigl(\CR(z,O(z))\CR(w,O(w))\bigr)^{-1/8}\cos\tfrac{h(z)-h(w)}2;\,O(z)\ne O(w)\Bigr].
\end{split}
\end{equation}
Let \(\Gamma_\varepsilon(z)\) be the average of \(\Gamma\) against a radial mollifier supported in the disc of radius \(\varepsilon\) around \(z\), with \(\varepsilon\) small compared with \(|z-w|\) and the distances to \(\partial D\). Then \(\Var\Gamma_\varepsilon(z)=\log\CR(z,D)-\log\varepsilon+\text{const}\) and \(\operatorname{Cov}(\Gamma_\varepsilon(z),\Gamma_\varepsilon(w))=G_D(z,w)\), so
\[
 \E\cos\tfrac12\bigl(\Gamma_\varepsilon(z)-\Gamma_\varepsilon(w)\bigr)=e^{-\frac18\Var(\Gamma_\varepsilon(z)-\Gamma_\varepsilon(w))}=(c\varepsilon)^{1/4}K_D(z,w)
\]
with \(c\) depending only on the mollifier. Now condition on \((A,h)\). If \(d(z,A)>\varepsilon\) and \(d(w,A)>\varepsilon\), the same computation in the components gives for the conditional mean \((c\varepsilon)^{1/4}\) times the sum of the two integrands in \eqref{eq:K}. In the first case the values agree. In the second case the Green function between the points is \(0\). By Koebe and \eqref{eq:mom} for one step, the other event has probability at most
\[
 (4\varepsilon)^{3/8}\bigl(\E\,\CR(z,O(z))^{-3/8}+\E\,\CR(w,O(w))^{-3/8}\bigr)=o(\varepsilon^{1/4}).
\]
Divide by \((c\varepsilon)^{1/4}\) and let \(\varepsilon\to0\). By Cauchy--Schwarz and \(c_{1/4}<\infty\) the integrands have the integrable bound
\[
 e^{G_D(z,w)/4}\bigl(\CR(z,O(z))\CR(w,O(w))\bigr)^{-1/8}.
\]
 This proves \eqref{eq:K}.

Since \(\frac12(h(z)-h(w))\in\{0,\pm\pi/2\}\), the cosine in \eqref{eq:K} is \(0\) or \(1\), and the last term is nonnegative. So \(\E[K_{O(z)}(z,w);O(z)=O(w)]\le K_D(z,w)\) for one single step in any domain. Using this twice, the same bound holds for one double step. By Lemma~\ref{le:steps}(b), given that \(z,w\) are in the same component after the double step, and given the geometry, this component is alive with probability \(1/2\). So \(\E[K_{O_1(z)}(z,w);\sigma_1]\le\frac12K_D(z,w)\). Now iterate.
\end{proof}

\begin{proposition}\label{pr:two}
With \(C_2=2C_0^2c_{1/4}^2\), for all \(D\), \(z\ne w\) in \(D\) and \(r,s>0\),
\[
 \Prob[d(z,\Upsilon)<r,\ d(w,\Upsilon)<s]\le C_2\,(rs)^{1/8}K_D(z,w).
\]
\end{proposition}
\begin{proof}
Consider the first double step. Outside \(\sigma_1\) the two events are conditionally independent given \(\cF_1\), because each of them is \(\cF_1\)-measurable or depends on the field in its own alive component. Their conditional probability is at most \(C_0^2(rs)^{1/8}(\CR(z,O_1(z))\CR(w,O_1(w)))^{-1/8}\). For alive points this is \eqref{eq:oneD}, and for killed points it follows from \(\1\{4r>\CR\}\le(4r/\CR)^{1/8}\). By Cauchy--Schwarz and \eqref{eq:mom} the mean of this bound is at most \(C_0^2c_{1/4}^2(rs)^{1/8}K_D(z,w)\). On \(\sigma_1\) repeat the argument in \(O_1(z)\), and so on. By Proposition~\ref{pr:K} the first \(n\) double steps contribute at most \(C_0^2c_{1/4}^2(rs)^{1/8}\sum_{m\ge0}2^{-m}K_D(z,w)\). What is left has probability at most \(\Prob(\sigma_n)\le2^{-n}\), which tends to \(0\).
\end{proof}

The factor \(e^{G_D/4}\) is of order \(|z-w|^{-1/4}\) near the diagonal. The true order of the two-point function is \(|z-w|^{-1/8}\) \cite{AL}, but we need only that the bound is integrable.

\section{The measure and the convergence in a fixed domain}\label{sec:measure}

For a Borel set \(B\subset D\) let
\[
 I_B=\iint_{B\times B}K_D(z,w)\,dz\,dw,\qquad J_B=\int_B\CR(z,D)^{-3/16}dz .
\]
We call \(B\) \emph{admissible} if both are finite. This holds if \(B\) lies in a compact subset of \(D\). If \(D\) is as in Theorem~\ref{th:rate}, it holds for all \(B\subset D\), because \(G_D(z,w)\le\log(\diam D/|z-w|)\) and \(2(\CR(z,D)\CR(w,D))^{-1/8}\le\CR(z,D)^{-1/4}+\CR(w,D)^{-1/4}\).

\begin{proposition}\label{pr:mu}
There is a random measure \(\mu=\mu_D\) on \(D\) such that for each admissible \(B\), almost surely and in \(L^2\), \(\mu_n(B):=\int_BM_n(z)\,dz\to\mu(B)\). Moreover \(\E(\mu(B)-\mu_n(B))^2\le c_{1/4}^2\,2^{-n}I_B\), \(\E\,\mu(dz)=\CR(z,D)^{-1/8}dz\) and \(\E[\mu\,|\,\cF_n]=\mu_n\).
\end{proposition}
\begin{proof}
Outside \(\sigma_n\) the increments \(M_{n+1}-M_n\) at \(z\) and \(w\) are conditionally independent given \(\cF_n\), with mean \(0\). On \(\sigma_n\), Cauchy--Schwarz in the domain \(O_n(z)\) and Lemma~\ref{le:steps} give \(\E[M_{n+1}(z)M_{n+1}(w)|\cF_n]\le\frac12c_{1/4}^2K_{O_n(z)}(z,w)\). With Proposition~\ref{pr:K},
\begin{equation}\label{eq:incr}
 \E(\mu_{n+1}(B)-\mu_n(B))^2\le\iint_{B\times B}\E[M_{n+1}(z)M_{n+1}(w);\sigma_n]\,dz\,dw\le\tfrac12c_{1/4}^2\,2^{-n}I_B .
\end{equation}
The increments are orthogonal, so \(\mu_n(B)\) converges almost surely and in \(L^2\), and the sum of \eqref{eq:incr} over the later steps gives the stated bound for the limit.

Almost surely this holds for all dyadic squares with closure in \(D\), and so \(\mu_n\) converges vaguely to a measure \(\mu\). Since \(\E\mu_n(dz)=\CR(z,D)^{-1/8}dz\) for every \(n\), \(\mu\) does not charge the edges of dyadic squares, and \(\mu(Q)=\lim\mu_n(Q)\) for these squares \(Q\). So \(\E\mu(dz)=\CR(z,D)^{-1/8}dz\). For admissible \(B\) approximate \(B\) by finite unions of such squares, with a small error in the measure \(\CR(z,D)^{-1/8}dz\). The error in \(\mu_n\) and in \(\mu\) is then small in mean, uniformly in \(n\), and \(\mu(B)=\lim\mu_n(B)\) follows. The last claim follows from the convergence in \(L^2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rate}, distance]
Let \(B\) be admissible and \(X_r=r^{-1/8}\Leb\{z\in B:d(z,\Upsilon)<r\}\). We compare \(X_r\) with its conditional mean given \(\cF_n\).

\emph{Fluctuation.} Given \(\cF_n\), the indicators of \(d(z,\Upsilon)<r\) and \(d(w,\Upsilon)<r\) are uncorrelated outside \(\sigma_n\). By Proposition~\ref{pr:two} with \(s=r\) in the domain \(O_n(z)\) and Proposition~\ref{pr:K}, for every \(r\),
\[
 \E\Var(X_r|\cF_n)\le C_2\iint_{B\times B}\E[K_{O_n(z)}(z,w);\sigma_n]\,dz\,dw\le C_2\,2^{-n}I_B .
\]

\emph{Mean.} Let \(e_n\) be the density in \(\E[X_r|\cF_n]-C_*\mu_n(B)=\int_Be_n(z)dz\). If \(z\) is alive, \eqref{eq:oneD} gives \(|e_n(z)|\le Cr^{1/16}\CR(z,O_n(z))^{-3/16}\). If \(z\) is killed, \(e_n(z)=r^{-1/8}\1\{d(z,\partial O_n(z))<r\}\), which has the same bound. By \eqref{eq:mom} with \(a=3/8\) the \(L^2\) norm of \(\CR(z,O_n(z))^{-3/16}\) is at most \(c_{3/8}^n\CR(z,D)^{-3/16}\). So the \(L^2\) norm of \(\int_Be_n\) is at most \(Cr^{1/16}c_{3/8}^nJ_B\).

\emph{Conclusion.} With Proposition~\ref{pr:mu},
\begin{equation}\label{eq:final}
 \|X_r-C_*\mu(B)\|_{L^2}\le C\bigl(2^{-n/2}I_B^{1/2}+r^{1/16}c_{3/8}^n\,J_B\bigr).
\end{equation}
Take \(n=\lfloor\log(1/r)/50\rfloor\). Then \(2^{-n/2}\le\sqrt2\,r^{0.0069}\) and \(r^{1/16}c_{3/8}^n\le r^{0.031}\). So
\begin{equation}\label{eq:adm}
 \E|X_r-C_*\mu(B)|^2\le C(I_B+J_B^2)\,r^{1/100}\qquad(0<r\le1),
\end{equation}
which is \eqref{eq:rate} for \(D\) as in Theorem~\ref{th:rate}, since \(I_B\le I_D\) and \(J_B\le J_D\).

\emph{Almost sure convergence.} By \eqref{eq:adm} and Borel--Cantelli, \(X_r\to C_*\mu(B)\) almost surely along \(r=2^{-k/m}\), \(k\to\infty\), for each integer \(m\ge1\). The area in the definition of \(X_r\) is monotone in \(r\). So for \(2^{-(k+1)/m}\le r\le2^{-k/m}\) the value \(X_r\) lies between \(2^{-1/(8m)}\) times the value at the left end and \(2^{1/(8m)}\) times the value at the right end. Let \(k\to\infty\) and then \(m\to\infty\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rate}, conformal radius]
Replace \(d(z,\Upsilon)<r\) by \(\CR(z,D\setminus\Upsilon)\le r\) in Section~\ref{sec:two} and in the last proof. By Proposition~\ref{pr:in}(c),
\[
 \Prob[\CR(z,D\setminus\Upsilon)\le r]=\Prob[T_\pi\ge\log(R/r)],\qquad R=\CR(z,D).
\]
By \eqref{eq:series} this is at most \(\frac4\pi(r/R)^{1/8}\), and \(r^{-1/8}\) times it differs from \(\frac4\pi R^{-1/8}\) by at most \(CR^{-1/8}(r/R)^{1/16}\). This replaces \eqref{eq:oneD}. If \(z\) is killed, \(\CR(z,D\setminus\Upsilon)=\CR(z,O_n(z))\) is \(\cF_n\)-measurable, and \(\1\{\CR\le r\}\) is at most \((r/\CR)^{1/8}\) and at most \((r/\CR)^{3/16}\). The area is again monotone in \(r\). Everything else is unchanged.
\end{proof}

In \(\Disk\), Theorem~\ref{th:rate} for \(B=\Disk\) and for all dyadic squares shows that almost surely the measures \(r^{-1/8}\1\{\CR(z,\Disk\setminus\Upsilon)\le r\}dz\) converge weakly to \(\frac4\pi\mu\). This is the conformal Minkowski content of \(A_{-2\lambda,2\lambda}\) as defined in \cite[Section~6]{SSV}.

\section{Properties of the measure}\label{sec:prop}

\begin{lemma}\label{le:prop}
Almost surely \(\mu=\mu_D\) is carried by \(\Upsilon\), gives no mass to the loops and no mass to any Borel set of Hausdorff dimension less than \(7/4\), and \(\mu(D)>0\).
\end{lemma}
\begin{proof}
\emph{Support.} Let \(J\) be a loop. By Lemma~\ref{le:steps}(c), \(\Int J\) is a killed component from some \(n\) on, so \(\mu_m(\Int J)=0\) for \(m\ge n\), and \(\mu(\Int J)=0\) by vague convergence.

\emph{Loops.} Let \(B\subset D\) be compact. Since \(\Leb(A_n)=0\), Proposition~\ref{pr:mu} gives \(\E[\mu(A_n\cap B)|\cF_n]=\int_{A_n\cap B}M_n(z)dz=0\). So \(\mu(A_n)=0\) for all \(n\), and each loop is contained in some \(A_n\).

\emph{Small sets.} Let \(z\ne w\) and \(m<n\). Outside \(\sigma_{m+1}\) the points are in different components or killed after \(m+1\) double steps, so \(\E[M_n(z)M_n(w)|\cF_{m+1}]=M_{m+1}(z)M_{m+1}(w)\). Decompose according to the last \(m\) for which \(\sigma_m\) holds. As in \eqref{eq:incr},
\[
 \E[M_n(z)M_n(w)]\le\Bigl(\tfrac12c_{1/4}^2\sum_{m\ge0}2^{-m}+1\Bigr)K_D(z,w)\qquad\text{for all }n .
\]
Let \(V\) be open with compact closure in \(D\), and \(\alpha<7/4\). The kernel \(|z-w|^{-\alpha}\) is lower semicontinuous and \(\mu_n\otimes\mu_n\to\mu\otimes\mu\) vaguely, so by Fatou's lemma
\[
 \E\iint_{V\times V}\frac{\mu(dz)\mu(dw)}{|z-w|^\alpha}\le C\iint_{V\times V}\frac{K_D(z,w)}{|z-w|^\alpha}\,dz\,dw<\infty,
\]
because \(\alpha+\frac14<2\). A finite measure with finite \(\alpha\)-energy gives no mass to Borel sets of dimension less than \(\alpha\). Let \(\alpha\uparrow7/4\) and \(V\uparrow D\).

\emph{Positivity.} Let \(\varphi:D\to D'\) be conformal and \(\Gamma'=\Gamma\circ\varphi^{-1}\). By uniqueness the explorations correspond, and \(\CR(\varphi(z),\varphi(O))=|\varphi'(z)|\CR(z,O)\). So \(\mu'_n(\varphi(dz))=|\varphi'(z)|^{15/8}\mu_n(dz)\), and the same holds for the limits. Hence \(p=\Prob(\mu(D)=0)\) does not depend on \(D\). As \(\E\mu(D)>0\), \(p<1\). Let \(N\) be the number of alive components after one double step. In each of them \(\mu\) is the measure constructed from \(\Gamma^O\), and \(\mu(A_1)=0\), so \(p=\E[p^N]\). By Proposition~\ref{pr:in}(e) the first single step leaves infinitely many components. Given them, each contains an alive component with probability at least \(1/2\), independently. So \(N=\infty\) almost surely and \(p=0\).
\end{proof}

\section{All carpets}\label{sec:all}

\begin{proof}[Proof of Theorem~\ref{th:main} in a disc: convergence and part (i)]
Call a bounded simply connected domain \(D\) \emph{good} if \(\int_D\CR(z,D)^{-a}dz<\infty\) for all \(a<1/2\). A disc is good.

\emph{Loops of good domains bound good domains.} Let \(D\) be good. By \eqref{eq:mom} the sum of \(\int_O\CR(z,O)^{-a}dz\) over all components \(O\) after \(n\) double steps has mean at most \(c_a^{2n}\int_D\CR(z,D)^{-a}dz<\infty\). By Lemma~\ref{le:steps}(c) the interior of every loop of the \(\CLE_4\) in \(D\) is such a component for some \(n\). By induction on the level, almost surely \(\Int L\) is good for every loop \(L\) of the nested \(\CLE_4\).

\emph{Inside \(L\).} Given \(L\) and everything outside it, the loops inside \(L\) form a nested \(\CLE_4\) in \(\Int L\). Let \(\mu_{K_L}\) be the measure of Proposition~\ref{pr:mu} in the domain \(\Int L\). It is finite, since its mean mass is \(\int\CR^{-1/8}<\infty\), and Lemma~\ref{le:prop} gives (i). For \(x\in\Int L\), \(d(x,K_L)\) is the distance to the carpet of this \(\CLE_4\), because a nearest point can be taken on the loop around \(x\) in it. Since \(\Int L\) is good, all its Borel subsets are admissible. So Theorem~\ref{th:rate} applies to \(B\cap\Int L\) for all dyadic squares \(B\), also those that meet \(L\).

\emph{Outside \(L\).} Let \(D\) be the disc or the interior of the loop that surrounds \(L\) one level above. We show that the area of \(\{x\notin\Int L:d(x,L)<r\}\) is \(o(r^{1/8})\) almost surely. Let \(r<d(L,\partial D)\), and let \(n\) be such that \(\Int L\) is killed after \(n\) double steps in \(D\). Then \(L\subset A_n\). If \(x\in D\setminus(\Int L\cup A_n)\) and \(d(x,L)<r\), the segment from \(x\) to a nearest point of \(L\) leaves \(O_n(x)\), so \(\CR(x,O_n(x))<4r\). By \eqref{eq:mom}
\[
 \E\Leb\{x\in D:\CR(x,O_n(x))<4r\}\le(4r)^ac_a^{2n}\int_D\CR(x,D)^{-a}dx .
\]
Take \(1/8<a<1/2\). By Borel--Cantelli along \(r=2^{-k}\) and monotonicity this area is \(o(r^{1/8})\) almost surely, for every \(n\).

The last two steps give \eqref{eq:main} for \(K_L\). For the outermost carpet apply Theorem~\ref{th:rate} and Lemma~\ref{le:prop} in the disc itself. The strip outside the disc has area \(O(r)\). There are countably many loops and dyadic squares, so all statements hold on one event of probability one.
\end{proof}

\begin{proof}[Proof in the plane]
The law of the loops contained in a fixed ball, for the nested \(\CLE_4\) in the disc of radius \(R\), converges in total variation as \(R\to\infty\), and the limit is the law of these loops for the ensemble in the plane \cite[Proposition~4 and Section~3.2]{KW}. For a loop \(L\) in the ball, \(K_L\) depends only on the loops in the ball. So the statement that \eqref{eq:main} and (i) hold for all \(L\) in the ball and all dyadic squares is an event for the loops in the ball. It has probability one for every large \(R\), and hence in the plane. Every loop is contained in some ball. Given \(L\), the loops inside \(L\) form a nested \(\CLE_4\) in \(\Int L\) also in the plane, so the normalization is the same.
\end{proof}

\begin{proof}[Proof of parts (ii) and (iii)]
Part (ii) follows from \eqref{eq:main}, since for small \(r\) the left side depends only on \(K\) near \(B\). For (iii) we work on the event that \eqref{eq:main} and (i) hold. Let \(Q\subset U\) be a closed dyadic square, \(V\supset Q\) an open set with compact closure in \(U\), and \(m\le|\varphi'|\le M\) on \(V\). For small \(r\)
\[
 \{x\in Q:d(x,K)<r/M\}\subset\{x\in Q:d(\varphi(x),\varphi(K\cap U))<r\}\subset\{x\in Q:d(x,K)<r/m\},
\]
because the segments that realize the distances stay in \(V\) and in \(\varphi(V)\). By the area formula and \eqref{eq:main}, all limit points as \(r\to0\) of \(r^{-1/8}\Leb\{y\in\varphi(Q):d(y,\varphi(K\cap U))<r\}\) lie between
\[
 C_*\,m^2M^{-1/8}\mu_K(Q)\qquad\text{and}\qquad C_*\,M^2m^{-1/8}\mu_K(Q).
\]
Now let \(\overline B\subset\varphi(U)\) and cover \(\varphi^{-1}(\overline B)\) by small dyadic squares. The squares that meet \(\varphi^{-1}(\partial B)\) have a total mass that tends to \(0\) with the mesh, because \(\varphi^{-1}(\partial B)\) has dimension one and so no mass by (i). On the other squares \(m\) and \(M\) can be taken arbitrarily close to \(|\varphi'|\). Summing over the squares and refining gives (iii).
\end{proof}

\section{Remarks}\label{sec:remarks}

\paragraph{The Miller--Schoug measure.} By \eqref{eq:adm} and the almost sure convergence for admissible sets, Proposition~\ref{pr:mu} and the restriction property of \(\CLE_4\) \cite{SW}, the measures \(\mu_D\) satisfy the axioms in \cite[Definition~1.1]{MS}. The uniqueness theorem \cite[Theorem~1.2]{MS} then says that \(\mu_D\) is a constant multiple of the measure constructed there, with one constant for all domains. Given a loop \(L\), this applies in \(\Int L\) and so to \(\mu_{K_L}\). For a Minkowski content that exists, this is \cite[Remark~1.3]{MS}.

\paragraph{The cosine of the field.} As in the proof of Proposition~\ref{pr:K}, \(M_n(z)\) is, up to a constant, the limit of \(\varepsilon^{-1/8}\E[\cos\frac12\Gamma_\varepsilon(z)|\cF_n]\). Alive components have value \(0\), and on killed ones the cosine of \(\pm\lambda\) vanishes. By Theorem~\ref{th:rate}, \(\mu\) is a function of \(\Upsilon\), so conditioning on \(\Upsilon\) and conditioning on all \(\cF_n\) give the same measure. So \(\mu\) is the measure of \cite[Theorem~1.3]{SSV} for \(a=b=2\lambda\), up to a constant.

\paragraph{A numerical check of the two-point bound.} We simulated the exploration for \(z=0\) and \(w=\varrho\) in \(\Disk\) by a radial \(\mathrm{SLE}_4(-1,-1)\) towards \(0\) that carries \(w\) along, with \(24000\) to \(32000\) samples at each of the distances \(\varrho=0.1\), \(0.02\) and \(0.002\). The script, its output and a table of all runs are in the source files. The right side of \eqref{eq:K} divided by \(K_D\), which should be \(1\), was \(1.000\pm0.002\), \(1.003\pm0.001\) and \(1.001\pm0.001\). The errors are one standard deviation and purely statistical. The time step adds a bias, which decreases when the step is refined: for \(\varrho=0.1\) and a step ten times larger the value is \(1.019\pm0.002\). The ratio \(2^n\E[K_{O_n};\sigma_n]/K_D\) for \(n=1\) was \(0.34\), \(0.60\) and \(0.83\). The script treats two points as separated once their Green function is below \(10^{-3}\), also if they are still in one component. The ratio therefore depends on this cut-off and is a lower estimate. It is at most \(1\), as Proposition~\ref{pr:K} requires. The density of \(\E[\mu(dz)\mu(dw)]\) agreed within one standard error (\(0.6\) to \(0.8\) percent) with a formula in theta functions that follows from \cite[Theorem~1.2]{AL}, if their limit is normalized by the one-point limits. The check does not test Euclidean neighbourhoods, the constant \(C_*\), the limit \(r\to0\), points far apart in the hyperbolic metric, or nested loops.

\paragraph{Open points.} We do not know the best rate in \eqref{eq:rate}. For other two-valued sets \(A_{-a,b}\) we do not prove that the content exists. The critical frequency is then \(\pi/(a+b)\) in place of \(1/2\), and the cosine of the jump \(2\lambda=\pi\) at this frequency is nonnegative exactly when \(a+b\ge4\lambda\). This suggests that part of the argument extends to that range, but we have not worked it out.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, write and run the numerical check, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}